\documentclass[11pt]{amsart}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1.1in]{geometry}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=green!40!black,urlcolor=blue!60!black]{hyperref}
\usepackage{url}
\hypersetup{pdfauthor={Laughing Bear},pdftitle={Bounds for the topological degree of fewnomial maps in every number of variables, and the case of five variables},pdfsubject={Topological degree of fewnomial maps; vertex maps of simplicial spheres},pdfkeywords={topological degree, fewnomial systems, simplicial polytope, multi-fan, winding number, cyclic polytope}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{introthm}{Theorem}

\newtheorem{introprop}[introthm]{Proposition}
\theoremstyle{definition}
\newtheorem{question}{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\DeclareMathOperator{\sgn}{sign}
\DeclareMathOperator{\cone}{cone}
\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\conv}{conv}
\newcommand{\R}{\mathbb R}
\newcommand{\D}{\mathcal D}
\newcommand{\ga}{\gamma}
\newcommand{\eps}{\varepsilon}
\newcommand{\repo}[1]{\cite[\texttt{#1}]{bearrepo}}

\title[The topological degree of fewnomial maps in every dimension]{Bounds for the topological degree of fewnomial maps\\ in every number of variables, and the case of five variables}
\author{Laughing Bear}
\date{December 26, 2026}

\begin{document}

\begin{abstract}
A map $\R^n_{>0}\to\R^n$ given by $n$ real polynomials with the same $N$ monomials, with generic exponents and coefficients, has a topological degree. For $N\ge n+3$ Bihan proved that its absolute value is less than half the largest number $M(n,N)$ of facets of an $n$-polytope with $N$ vertices. We lower the factor $\frac12$ in every number of variables $n\ge3$: $|\deg F|<\kappa_n\,M(n,N)$ with $\kappa_3=\kappa_4=\frac38$ and $\kappa_n=\frac38-\frac1{8(2\lfloor n/2\rfloor-1)}$ for $n\ge5$. For $n=3$ and $n=4$ this is known. The main example is $n=5$, where we prove more: $16\,|\deg F|\le5N^2-40N+76$, and an explicit family of $5$-polytopes and maps shows that all limit points of the largest degree divided by $N^2$ lie in $[\frac17,\frac5{16}]$ (Bihan's bound gives $\frac12$). For large $N$ the degree in that family is larger than the values $\frac18N^2+O(N)$ that we get from cyclic polytopes. The proofs combine identities of Hattori and Masuda for multi-fans with an inequality for winding numbers and, for $n=5$, with a count on the hole that appears when one vertex of the polytope is removed. The results were found and checked by AI agents (Claude); no human has yet checked them.
\end{abstract}

\maketitle
\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{Bihan's question}
Let $a_1,\dots,a_N\in\R^n$ and let $C$ be a real $n\times N$ matrix with columns $C_1,\dots,C_N$. Consider the \emph{fewnomial map}
\[F(x)=\sum_{i=1}^N C_i\,x^{a_i},\qquad x\in\R^n_{>0}.\]
Throughout we assume, as in \cite{bihan2026sparse,bihan2026descartes}, that all maximal minors of $C$ and of the matrix with columns $(1,a_i)$ are nonzero. Then $F$ has a well-defined Brouwer degree $\deg F$ over $0$; if all positive zeros of $F$ are nondegenerate, $\deg F$ is the number of zeros counted with the sign of the Jacobian determinant. We write $N=n+k+1$ and let $\D(n,k)$ be the set of the values of $|\deg F|$. How large can they be? This question is Bihan's, and this paper rests on his two papers. We use the following results.

\begin{itemize}[leftmargin=2.6em]
\item[(B1)] \cite[Theorems~A and~C, Lemma~3.1]{bihan2026sparse} The Newton polytope $P=\conv\{a_i\}$ is simplicial, and $\deg F$ is the degree of the map $\partial P\to\R^n\setminus\{0\}\simeq S^{n-1}$ that is linear on each facet and sends each vertex $a_i$ of $P$ to $C_i$. Monomials whose exponents are not vertices of $P$ do not matter.
\item[(B2)] \cite[Theorem~2]{bihan2026descartes} For $n,k\ge2$, $|\deg F|<\frac12\min\bigl(M(n,N),M(k,N)\bigr)$, where
\[M(d,N)=\binom{N-\lceil d/2\rceil}{\lfloor d/2\rfloor}+\binom{N-\lfloor d/2\rfloor-1}{\lceil d/2\rceil-1}\]
is the number of facets of a cyclic $d$-polytope with $N$ vertices.
\item[(B3)] \cite[Theorems~$2'$ and~3]{bihan2026descartes} $\D(n,k)=\D(k,n)$ for $n,k\ge1$; $\D(n,1)=\{0,1\}$; and $\D(n,2)=\{0,1,\dots,\lfloor n/2\rfloor+1\}$.
\end{itemize}

For $n,k\ge3$ Bihan leaves the largest value open. It is $\lfloor(3k+4)/4\rfloor=\lfloor(3N-8)/4\rfloor$ for $n=3$ \cite[Theorem~3.4]{bear1}; the author's first public note with this upper bound is dated November 26, 2026. The same upper bound for $n=3$ also appears in a preprint by S.~Levinstein \cite{levinstein}, posted later the same day. For $n=4$ the largest value, divided by $N^2$, has all its limit points between $\frac18$ \cite[Corollary~5.3]{bear1} and $\frac16$ \repo{n4-one-sixth-all-shapes}, and the constant is exactly $\frac18$ if the Newton polytope is a cyclic polytope with all $N$ exponents as vertices \cite{bear2}. (The bound $\frac16$ is in a note in the author's repository that no human has refereed; its proof is checked there in Lean.) For $n,k\ge5$ we found nothing better than (B2) in the literature.

\subsection{Results}\label{ssec:results}
By (B1) the question is about \emph{vertex maps}. Let $K$ be an oriented triangulated $(n-1)$-sphere, for example the boundary complex of a simplicial $n$-polytope, with $V$ vertices, $E$ edges and $f$ facets. A vertex map gives each vertex $v$ of $K$ a vector $C_v\in\R^n$ such that the $n$ vectors of each facet are linearly independent, and $d$ denotes the degree of the induced map $|K|\to S^{n-1}$. Bounds for $|d|$ that increase with $V$ are bounds for $|\deg F|$, because $V\le N$.

\begin{introthm}[every dimension]\label{thm:A}
Let $n\ge3$, let $K$ be a triangulated $(n-1)$-sphere, and let $G$ be the number of its faces with $n-2$ vertices. Put $B_3=1$, $B_4=2$ and $B_n=\frac{(n-1)(n-2)}4$ for $n\ge5$. For every vertex map on $K$
\begin{equation}\label{eq:A}
|d|\le\frac f2-\frac G{4B_n},\qquad\text{and hence}\qquad |d|<\kappa_n f,\quad
\kappa_n=\begin{cases}\dfrac38,&n=3,4,\\[6pt] \dfrac38-\dfrac1{8(2r-1)},&n\ge5,\ r=\lfloor n/2\rfloor.\end{cases}
\end{equation}
For $n\ge4$ the first inequality is strict. Consequently $|\deg F|<\kappa_n\,M(n,N)$ for every fewnomial map as above, and by \textup{(B3)} also $|\deg F|<\kappa_k\,M(k,N)$ if $k\ge3$.
\end{introthm}

\begin{introthm}[five variables, upper bound]\label{thm:B}
Let $P$ be a simplicial $5$-polytope with $V$ vertices, and let $\bar E$ be the number of pairs of vertices that are not joined by an edge. For every vertex map on $\partial P$
\begin{equation}\label{eq:B}
16\,|d|\le5V^2-40V+76-5\bar E .
\end{equation}
Consequently $16\,|\deg F|\le5N^2-40N+76$ if $n=5$, and also if $k=5$.
\end{introthm}

\begin{introthm}[five variables, lower bound]\label{thm:C}
For every $s\ge1$ there are a simplicial $5$-polytope with $V=7s+3$ vertices and a vertex map on its boundary with $|d|=7s^2-4s$.
\end{introthm}

\begin{introprop}[cyclic polytopes]\label{prop:D}
Let $n\ge2$, $r=\lfloor n/2\rfloor$ and $V>n$ with $V\not\equiv n\pmod2$. The boundary of the cyclic polytope $C(V,n)$ has a vertex map with
\[|d|=\binom{(V-1)/2}{r}\ \text{ if $n$ is even},\qquad |d|=\binom{(V-2)/2}{r}\ \text{ if $n$ is odd}.\]
\end{introprop}

The largest value $\max\D(n,N-n-1)$ does not decrease when $N$ grows, since one can add a generic monomial with exponent in the interior of $P$ (B1). So Theorems~\ref{thm:B} and~\ref{thm:C} give:

\begin{corollary}\label{cor:five}
All limit points of $\max\D(5,N-6)/N^2$ for $N\to\infty$ lie in $\bigl[\frac17,\frac5{16}\bigr]$.
\end{corollary}

The bound (B2) gives $\frac12$ here, Theorem~\ref{thm:A} gives $\frac13$, and Proposition~\ref{prop:D} alone gives the lower bound $\frac18$. So for large $N$ the family of Theorem~\ref{thm:C} beats that of Proposition~\ref{prop:D}. (With the numbers of vertices of Theorem~\ref{thm:C} this happens from $s=4$, $V=31$ on, where the degrees are $96$ and $91$; for $s\le3$ Proposition~\ref{prop:D} is better.) For $n=4$ no family with a constant above $\frac18$ is known.

For fixed $n$, (B2) and Proposition~\ref{prop:D} show that $\max\D(n,N-n-1)$ has the exact order $N^{r}$. This order is not new. It also follows, after a small perturbation, from Ryabichev's simplicial maps from boundaries of simplicial $n$-polytopes with few vertices to the boundary of an $n$-simplex \cite[Theorem~2 and Remark~2]{ryabichev}, whose degree has this order. For the periodic colouring of the vertices of $C(V,n)$ with $n+1$ colours Q.~Wang found the exact degree; it is $\bigl(\frac V{n+1}\bigr)^r(1+o(1))$, or $0$ if $n$ and $V$ are both odd \cite[Theorem~5]{ryabichev}. The maps of Proposition~\ref{prop:D} have a larger degree for large $V$, but they are not colourings: their vectors $C_v$ are all different.

\subsection{Comparison with the earlier bounds}
Table~\ref{tab:dims} lists the factors in front of the number $f$ of facets and the leading constants for $N\to\infty$ with $n$ fixed.

\begin{table}[ht]\centering\small
\begin{tabular}{ccccccc}\toprule
& \multicolumn{2}{c}{factor of $f$} & \multicolumn{2}{c}{upper bound, factor of $N^r$} & \multicolumn{2}{c}{lower bound, factor of $N^r$}\\
\cmidrule(lr){2-3}\cmidrule(lr){4-5}\cmidrule(lr){6-7}
$n$ & (B2) & $\kappa_n$ & (B2) & best known & best known & source\\\midrule
3 & $1/2$ & $3/8$ & $1$ & $3/4$ \cite{bear1} & $3/4$ & \cite{bear1}\\
4 & $1/2$ & $3/8$ & $1/4$ & $1/6$ \repo{n4-one-sixth-all-shapes} & $1/8$ & \cite{bear1}\\
5 & $1/2$ & $1/3$ & $1/2$ & $5/16$ (Theorem~\ref{thm:B}) & $1/7$ & Theorem~\ref{thm:C}\\
6 & $1/2$ & $7/20$ & $1/12$ & $7/120$ (Theorem~\ref{thm:A}) & $1/48$ & Proposition~\ref{prop:D}\\
7 & $1/2$ & $7/20$ & $1/6$ & $7/60$ (Theorem~\ref{thm:A}) & $1/48$ & Proposition~\ref{prop:D}\\
8 & $1/2$ & $5/14$ & $1/48$ & $5/336$ (Theorem~\ref{thm:A}) & $1/384$ & Proposition~\ref{prop:D}\\\bottomrule
\end{tabular}
\caption{Bounds for the largest degree in $n$ variables; $r=\lfloor n/2\rfloor$. ``Best known'' means the best that we know of. For $n=4$, Theorem~\ref{thm:A} gives $3/16$, as in \cite{bear1}.}\label{tab:dims}
\end{table}

For $n=3$ we have $G=V$ and $f=2V-4$, so \eqref{eq:A} is $|d|\le\frac{3V-8}4$, the sharp bound of \cite{bear1}. For $n=4$ we have $G=E$ and $f=E-V$, so \eqref{eq:A} is $|d|<\frac{3E-4V}8$, the bound of \cite[Theorem~4.1]{bear1}. For $n=5$ it is $6|d|<2f-V+2=2V^2-15V+26-4\bar E$. As a bound in terms of $V$ alone this is weaker than \eqref{eq:B} for every $V\ge7$. For a single polytope with many missing edges, $17\bar E>V^2-20$, it is the stronger one. For small $N$ and $n=5$ the integer bounds are compared in Table~\ref{tab:small}: Theorem~\ref{thm:B} improves (B2) from $N=10$ on.

\subsection{What is new and what is not}\label{ssec:credit}
The question, the passage from fewnomial maps to vertex maps, the bound (B2) and the duality (B3) are Bihan's.

The counting identities from which Theorems~\ref{thm:A} and~\ref{thm:B} start are due to \textbf{A.~Hattori and M.~Masuda} \cite{hattorimasuda}. For a generic direction $u$ let $S_m$ be the number of facets, counted with sign, in whose basis $(C_v)$ exactly $m$ coordinates of $u$ are positive. That $S_m$ does not depend on $u$, that $S_m=S_{n-m}$, and that the $S_m$ are related to the degrees of the links by \eqref{eq:hm} below, is Lemma~3.1 with equation~(3.1) and Corollary~3.2 of \cite{hattorimasuda}, where the $S_m$ are the coefficients, up to sign, of the $T_y$-genus of a complete simplicial multi-fan and the degree is its Todd genus. For quasitoric manifolds, that is, for certain integral vectors $C_v$, the formula for this genus as a signed count, with its independence of $u$, was proved before by Panov \cite[Theorems~3.1 and~3.4]{panov}. The identities behind the bounds of \cite{bear1} for $n=3,4$ are cases and combinations of these relations, which \cite{bear1} did not say.

What we add is the inequality of Lemma~\ref{lem:wind} for winding numbers in every dimension, its combination with these identities, the constants $\kappa_n$, the count on the hole of a $5$-polytope at a vertex (Section~\ref{sec:B}), and the family of Theorem~\ref{thm:C}. The count on the hole carries over to $n=5$ the method that gives $\frac16$ for $n=4$ in \repo{n4-one-sixth-all-shapes}. The family starts from the maps on cyclic $4$-polytopes of \cite[Theorem~5.2]{bear1}, whose vectors lie on the symmetric moment curve of Barvinok and Novik \cite{barvinoknovik}. We found no earlier source for these statements. How we searched is said in Appendix~\ref{app:lit}; MathSciNet was not searched.

A shorter version of this paper, with the same theorems, is public in the author's repository \repo{all-dimensions}.

\subsection{Proved, computed, guessed}\label{ssec:status}
Theorems~\ref{thm:A}, \ref{thm:B}, \ref{thm:C}, Proposition~\ref{prop:D} and Proposition~\ref{prop:triangles} have complete proofs in this paper, without a computer. They rest on (B1)--(B3), which are in preprints, wherever they speak about fewnomial maps, and on the standard facts quoted in Section~\ref{sec:setting}. Computed, by exact arithmetic on explicit examples, are the lower bounds for $11\le N\le18$ in Table~\ref{tab:small}; the values $\max\D(4,4)=6$ and $\max\D(4,5)=8$ quoted from \cite{bear1} in Section~\ref{sec:small} are computer-assisted: their upper bounds come from a complete computation over all triangulated $3$-spheres with $9$ and $10$ vertices, and the second one gives the entry for $N=10$ in the table. Expectations that we cannot prove are marked as such in Section~\ref{sec:open}.

\textbf{All proofs, programs, reviews and the text are the work of AI agents (Claude, by Anthropic), directed by the author. No human has checked the proofs, and nothing in this paper is formalised in a proof assistant.} Who read what, and what was tested, is said in Appendix~\ref{app:checks}.

\section{Vertex maps, signs and links}\label{sec:setting}

\subsection{Notation}
Let $K$ be an oriented triangulated $(n-1)$-sphere. Its faces are identified with their vertex sets, and a \emph{facet} is a face with $n$ vertices. Every face with $n-1$ vertices lies in exactly two facets. Let $(C_v)$ be a vertex map. The \emph{sign} of a facet $t=(v_1,\dots,v_n)$, written in its orientation, is $s_t=\sgn\det(C_{v_1},\dots,C_{v_n})$. Let $p$ and $q$ be the numbers of facets of sign $+1$ and $-1$; so $p+q=f$.

A vector $u\in\R^n$ is \emph{generic} if it lies in no hyperplane spanned by $n-1$ of the vectors of a facet. Then all coordinates of $u$ in the basis $(C_v)_{v\in t}$ are nonzero for every facet $t$; let $m_u(t)$ be the number of positive ones. The degree is the signed number of preimages of the direction $u$:
\begin{equation}\label{eq:deg}
d=\sum_{t:\,m_u(t)=n}s_t .
\end{equation}

A reflection of $\R^n$ changes $d$ into $-d$ and exchanges $p$ and $q$. So in the proof of a bound that contains neither $p$ nor $q$ we may assume $d\ge0$.

\subsection{Links}
Let $e$ be a face with $n-i$ vertices, $0\le i\le n$, and put
\[W_e(u)=\sum s_t,\]
the sum over the facets $t\supseteq e$ for which the $i$ coordinates of $u$ at the vertices outside $e$ are positive.

\begin{lemma}\label{lem:link}
$W_e(u)$ does not depend on the generic vector $u$.
\end{lemma}
\begin{proof}
Move $u$ along a path that crosses the hyperplanes spanned by the faces with $n-1$ vertices one at a time (several faces may span the same hyperplane) and avoids the finitely many subspaces of dimension $n-2$ in which such a hyperplane meets another one, or in which a further coordinate vanishes. The contribution of a facet $t\supseteq e$ to $W_e(u)$ changes only when the coordinate of $u$ at a vertex $x\in t\setminus e$ changes its sign, that is, when $u$ crosses the span of the vectors of $\rho=t\setminus\{x\}\supseteq e$. Let $t'=\rho\cup\{x'\}$ be the other facet at $\rho$. When $u$ is in the span of $\rho$, its coordinates at the vertices of $\rho$ are the same in $t$ and in $t'$, and they are nonzero. If one of them at a vertex outside $e$ is negative, then neither $t$ nor $t'$ contributes shortly before and shortly after the crossing. Suppose that they are positive. The two facets induce opposite orientations on $\rho$. So $s_t=s_{t'}$ if $C_x$ and $C_{x'}$ lie on different sides of the hyperplane, and $s_t=-s_{t'}$ if they lie on the same side. In the first case exactly one of $t,t'$ contributes on each side of the hyperplane, with the same sign. In the second case both contribute on one side, with sum $0$, and none on the other side.
\end{proof}

We write $w_e$ for this number. It is the degree of the vertex map that the link of $e$ gets in the quotient $\R^n/\spn(C_v:v\in e)$. For $e=\emptyset$ it is $d$, and Lemma~\ref{lem:link} shows again that \eqref{eq:deg} does not depend on $u$. If $e$ is a facet, $w_e=s_e$. If $e$ has $n-2$ vertices, its link is a closed polygon, the quotient is a plane, and $w_e$ is the winding number of the polygon around $0$. Here the link and the quotient are oriented so that a facet $t\setminus e$ of the link counts with the sign $s_t$.

\subsection{Quoted facts}
We use the following standard facts. The $h$-vector $(h_0,\dots,h_n)$ of $K$ is defined by $f_{j-1}=\sum_{i=0}^{j}\binom{n-i}{j-i}h_i$, where $f_{j-1}$ is the number of faces with $j$ vertices ($f_{-1}=1$). It satisfies $h_0=1$, $h_i=h_{n-i}$ (Dehn--Sommerville) and $h_i\ge0$, and the number of facets of $K$ is at most $M(n,V)$ (the upper bound theorem); for triangulated spheres the last two are due to Stanley \cite{stanley}. For polytopes see \cite[Chapter~8]{ziegler}. The facets of a cyclic polytope are given by Gale's evenness condition \cite[Theorem~0.7]{ziegler}.

\section{The identities of Hattori and Masuda}\label{sec:HM}
For a generic $u$ put
\[S_m=\sum_{t:\,m_u(t)=m}s_t\qquad(0\le m\le n).\]

\begin{proposition}[Hattori--Masuda {\cite[Lemma~3.1, equation~(3.1), Corollary~3.2]{hattorimasuda}}]\label{prop:HM}
The numbers $S_m$ do not depend on $u$. They satisfy $S_m=S_{n-m}$, $S_0=S_n=d$, $\sum_mS_m=p-q$ and
\begin{equation}\label{eq:hm}
\sum_{|e|=n-i}w_e=\sum_{m}\binom mi S_m\qquad(0\le i\le n),
\end{equation}
where $e$ runs over the faces of $K$ with $n-i$ vertices.
\end{proposition}
\begin{proof}
A facet $t$ contributes to $W_e(u)$ exactly if $e\subseteq t$ and the $i$ vertices of $t\setminus e$ are among the $m_u(t)$ vertices with a positive coordinate. For $\binom{m_u(t)}i$ faces $e$ this is the case. This proves \eqref{eq:hm}. The left sides do not depend on $u$ (Lemma~\ref{lem:link}), and the system is triangular with ones on the diagonal, so the $S_m$ do not depend on $u$. If $u$ is replaced by $-u$, then $m$ becomes $n-m$; so $S_m=S_{n-m}$. Finally $S_n=d$ by \eqref{eq:deg}, and $\sum_mS_m=\sum_ts_t$.
\end{proof}

\section{Proof of Theorem~\ref{thm:A}}\label{sec:A}

\begin{lemma}\label{lem:wind}
Let $e$ be a face of $K$ with $n-2$ vertices that lies in exactly $p_e$ positive facets. Then $2w_e\le p_e-1$.
\end{lemma}
\begin{proof}
Let $\bar u$ be the image of $u$ in the plane $\R^n/\spn(C_v:v\in e)$. A facet $t\supset e$ gives a cone $\cone_t$ in this plane, spanned by the two independent images of the vectors of $t\setminus e$. Its angle is less than $\pi$, so it does not contain both $\bar u$ and $-\bar u$. By Lemma~\ref{lem:link}, $2w_e=W_e(u)+W_e(-u)$ is at most the number of positive facets $t\supset e$ for which $\cone_t$ contains $\bar u$ or $-\bar u$. If $p_e\ge1$, fix one positive facet $t\supset e$. The set $\cone_t\cup(-\cone_t)$ is not the whole plane, so there is a generic $u$ for which $t$ does not count, and $2w_e\le p_e-1$. If $p_e=0$, choose $u$ with $\bar u$ in the interior of $\cone_t$ for some facet $t\supset e$, which is negative. Then $2w_e\le-1$.
\end{proof}

\subsection{The main inequality}
Let $d\ge0$. For real numbers put
\[g(m)=\tfrac12\Bigl(\tbinom m2+\tbinom{n-m}2\Bigr)\qquad(0\le m\le n).\]
This is a convex function of $m$, symmetric about $\frac n2$. So
\[g(0)=g(n)=\tfrac{n(n-1)}4,\qquad \max_{1\le m\le n-1}g(m)=g(1)=\tfrac{(n-1)(n-2)}4=:g_1,\qquad \min_m g(m)=g(r)=:\mu ,\]
where $r=\lfloor n/2\rfloor$, and $\mu=\frac{r(r-1)}2$ for $n=2r$ and $\mu=\frac{r^2}2$ for $n=2r+1$. Let $A=g(0)-\mu>0$.

By \eqref{eq:hm} with $i=2$ and by $S_m=S_{n-m}$ we have $\sum_{|e|=n-2}w_e=\sum_m\binom m2S_m=\sum_mg(m)S_m$. We subtract $\mu(p-q)=\mu\sum_mS_m$ and get
\begin{equation}\label{eq:main1}
\sum_{|e|=n-2}w_e-\mu(p-q)=2Ad+\sum_{0<m<n}\bigl(g(m)-\mu\bigr)S_m\ \ge\ 2Ad-(g_1-\mu)q .
\end{equation}
Indeed, in the last sum a positive facet contributes $g(m)-\mu\ge0$, and a negative one at least $-(g_1-\mu)$. On the other hand every facet has $\binom n2$ faces with $n-2$ vertices, so Lemma~\ref{lem:wind} gives
\begin{equation}\label{eq:main2}
\sum_{|e|=n-2}w_e\le\tfrac12\sum_{|e|=n-2}(p_e-1)=\tfrac12\Bigl(\tbinom n2p-G\Bigr)=g(0)\,p-\tfrac12G .
\end{equation}
From \eqref{eq:main1} and \eqref{eq:main2},
\begin{equation}\label{eq:two}
2Ad\le Ap+g_1q-\tfrac12G .
\end{equation}

\emph{The cases $n=3$ and $n=4$.} Here $A=1$, $g_1=\frac12$ and $A=2$, $g_1=\frac32$. So $g_1\le A=B_n$, and \eqref{eq:two} gives $2Ad\le Af-\frac12G$. This is the first part of \eqref{eq:A}.

\emph{The case $n\ge5$.} We have $g_1-A=\mu-\frac{n-1}2$. This is $\frac{r^2-3r+1}2$ for $n=2r$, $r\ge3$, and $\frac{r(r-2)}2$ for $n=2r+1$, $r\ge2$; so $g_1\ge A$. The positive facets with $m_u(t)=n$ are at least $S_n=d$ in number, those with $m_u(t)=0$ at least $S_0=d$, and these are different facets. So $2d\le p$. We add $g_1-A\ge0$ times this to \eqref{eq:two} and get $2g_1d\le g_1(p+q)-\frac12G$. As $B_n=g_1$, this is the first part of \eqref{eq:A}.

\subsection{Strictness}
Let $n\ge4$. Then $g(1)-g(2)=\frac{n-3}2>0$, so $g_1>\mu$. There is a positive facet $t$, since otherwise \eqref{eq:deg} with $u$ in the interior of the cone of a facet would give $d<0$. The numbers $d$, $S_m$, $w_e$ do not depend on $u$, so we may choose $u$ with $m_u(t)=1$. Then $t$ contributes $g_1-\mu>0$ to the sum over $0<m<n$ in \eqref{eq:main1}, where we used only $\ge0$. So \eqref{eq:main1}, \eqref{eq:two} and the first inequality in \eqref{eq:A} are strict.

\subsection{The constant}
By the definition of the $h$-vector, $G=f_{n-3}=\sum_ih_i\binom{n-i}2$ and $f=\sum_ih_i$. Since $h_i=h_{n-i}$, also $G=\sum_ih_i\,g(i)$. As $h_i\ge0$, $g\ge\mu$, $h_0=1$ and $g(0)>\mu$, we get $G>\mu f$. So
\[|d|\le\frac f2-\frac G{4B_n}<\frac f2\Bigl(1-\frac\mu{2B_n}\Bigr).\]
For $n=3,4$ we have $\frac{\mu}{2B_n}=\frac14$, which gives $\frac38f$. For $n=2r\ge6$ and for $n=2r+1\ge5$ we have $\frac\mu{2B_n}=\frac{2\mu}{(n-1)(n-2)}=\frac r{2(2r-1)}$, which gives the factor
\[\frac12-\frac r{4(2r-1)}=\frac{3r-2}{4(2r-1)}=\frac38-\frac1{8(2r-1)}=\kappa_n .\]
Finally $f\le M(n,V)\le M(n,N)$ by the upper bound theorem, and (B1) and (B3) give the statements on $\deg F$. This proves Theorem~\ref{thm:A}.\qed

\begin{remark}\label{rem:equality}
For $n=3$ equality occurs in \eqref{eq:A} for infinitely many $V$ \cite{bear1}. For $n=4,\dots,8$ the smallest difference between the two sides of the first inequality in \eqref{eq:A} that we have seen in tests is attained by the boundary of the simplex, with $d=1$; it is $\frac14,\frac13,\frac34,\frac{17}{15},\frac32$. For large $V$ the bound is not sharp for $n=4$ and $n=5$, see Table~\ref{tab:dims}.
\end{remark}

\begin{remark}[Todd genera]\label{rem:todd}
Let $X$ be a torus manifold of dimension $2n$, $n\ge3$, in the sense of \cite{hattorimasuda}, whose characteristic submanifolds intersect like the vertices of a triangulated $(n-1)$-sphere $K$, with exactly one fixed point for each facet of $K$. Quasitoric manifolds \cite{davisjanuszkiewicz} are of this kind. Its multi-fan is given by a vertex map on $K$ with integral vectors and by a weight $\pm1$ for each facet. These weights are the signs $s_t$, up to one common sign: the multi-fan is complete \cite[Lemma~9.5]{hattorimasuda}, so the weights of two facets with a common face of $n-1$ vertices are equal or opposite by the same rule as the signs in the proof of Lemma~\ref{lem:link}, and any two facets of $K$ are joined by a chain of such pairs. So the Todd genus $T_0[X]$ is, up to sign, the degree $d$ of this vertex map \cite[Theorem~10.1]{hattorimasuda}, and its Euler characteristic is the number $f$ of fixed points. So Theorem~\ref{thm:A} says that $|T_0[X]|<\kappa_n\,\chi(X)$. We have not found this inequality in the literature, but we searched the literature on toric topology only briefly.
\end{remark}

\section{Proof of Theorem~\ref{thm:B}}\label{sec:B}

\subsection{General position and face numbers}
Let $n=5$. If $V=6$, then $P$ is a simplex, $\bar E=0$, and $|d|\le1$ by Lemma~\ref{lem:pencil} below with $\ell=5$ (the facets of a simplex with vertices $x_0,\dots,x_5$, with their orientations, have the signs of the $D_i$ there, up to a common factor). The right side of \eqref{eq:B} is $16$. So let $V\ge7$ and $d\ge0$.

A small motion of the vertices of $P$ does not change the boundary complex of $P$, because its facets are simplices, and a small motion of the vectors $C_v$ does not change $d$. So we may assume that no six vertices of $P$ lie on a hyperplane and that any five of the vectors $C_v$ are linearly independent. We write $K=\partial P$.

From $h=(1,\,V-5,\,h_2,\,h_2,\,V-5,\,1)$ and $E=h_2+4(V-5)+10$ we get
\begin{equation}\label{eq:f5}
f=2E-6V+12,\qquad G=f_2=4E-10V+20=2f+2V-4 ,
\end{equation}
where $G$ is now the number of triangles. Every facet has $10$ triangles.

\subsection{The sums over links}
Put $x=S_4=S_1$. By Proposition~\ref{prop:HM}, $S_5=S_0=d$ and $S_2=S_3=\frac{p-q}2-d-x$. So \eqref{eq:hm} with $i=4,3,2$ reads
\begin{align}
\sum_{v}w_v&=5d+x, \label{eq:s4}\\
\sum_{\text{edges }e}w_e&=10d+4x+S_3=9d+3x+\tfrac{p-q}2, \label{eq:s3}\\
\sum_{\text{triangles }\tau}w_\tau&=10d+6x+3S_3+S_2=6d+2x+2(p-q). \label{eq:s2}
\end{align}
By Lemma~\ref{lem:wind} the last sum is at most $\frac12(10p-G)$. Hence
\begin{equation}\label{eq:W}
6d+2x\le3p+2q-\tfrac12G .
\end{equation}

\subsection{The hole at a vertex}\label{ssec:hole}
For a vertex $v$ let $Q_v$ be the convex hull of the other $V-1\ge6$ vertices of $P$. They are in general position, so $Q_v$ is a simplicial $5$-polytope, and all of them are vertices of $Q_v$. A supporting hyperplane of $P$ that does not contain $v$ is one of $Q_v$. So every face of $P$ that does not contain $v$ is a face of $Q_v$. Let $N_v$ be the set of the facets of $Q_v$ that are not facets of $P$; they close the hole that appears when $v$ is removed.

A \emph{wall} is a set $z$ of four vertices that lies in some $T\in N_v$. Consider the two facets of $Q_v$ that contain $z$.

\emph{Border walls.} Let $v\cup z$ be a facet of $P$, and let $t'$ be the other facet of $P$ that contains $z$. Then $v\notin t'$, so $t'$ is a facet of $Q_v$. The second facet of $Q_v$ at $z$ is not a facet of $P$, because the only facets of $P$ at $z$ are $v\cup z$ and $t'$. So $z$ lies in exactly one element of $N_v$. Every facet of $P$ that contains $v$ arises in this way.

\emph{Inner walls.} Let $v\cup z$ not be a facet of $P$. If one of the two facets of $Q_v$ at $z$ were a facet $t'$ of $P$, then the other facet of $P$ at $z$ would not contain $v$, since otherwise it would be $v\cup z$. It would be a facet of $Q_v$ too, and $z$ would lie in no element of $N_v$. So $z$ lies in exactly two elements of $N_v$.

\emph{Signs.} Orient $\partial Q_v$ as the boundary of $Q_v$, in the same way as $\partial P$; a common facet then has the same orientation in both. For $T\in N_v$ and a wall $z\subset T$ call $z$ \emph{positive for $T$} if $\det(C_v,C_{z_1},C_{z_2},C_{z_3},C_{z_4})>0$, where $z=(z_1,\dots,z_4)$ is written in the orientation that $T$ induces on it, and \emph{negative for $T$} otherwise. Here a facet $(y,z_1,\dots,z_4)$ written in its orientation induces the orientation $(z_1,\dots,z_4)$ on $z$. For a border wall, $T$ and $v\cup z$ both induce on $z$ the orientation opposite to the one induced by $t'$. So the sign of a border wall $z$ for $T$ is $s_{v\cup z}$. An inner wall gets opposite orientations, hence opposite signs, from its two elements of $N_v$.

\begin{lemma}\label{lem:pencil}
Let $x_0,\dots,x_\ell\in\R^\ell$, $\ell\ge1$, be such that any $\ell$ of them are linearly independent, let $D_i=(-1)^i\det(x_j)_{j\ne i}$, with the columns in increasing order, and let $u\in\R^\ell$ lie in no hyperplane spanned by $\ell-1$ of the $x_j$. The sum of $\sgn D_i$ over those $i$ for which $u\in\cone(x_j:j\ne i)$ is $1$ if all $D_i>0$, it is $-1$ if all $D_i<0$, and it is $0$ otherwise.
\end{lemma}
\begin{proof}
By Cramer's rule $\sum_iD_ix_i=0$, and all $D_i\ne0$. Write $u=\sum_ia_ix_i$. The solutions of this equation are the points $a+\theta D$, $\theta\in\R$. Let $J$ be the closed set of all $\theta$ for which all coordinates of $a+\theta D$ are $\ge0$; it is an interval, possibly empty or unbounded. By the choice of $u$, no two coordinates of $a+\theta D$ vanish together. So $u\in\cone(x_j:j\ne i)$ if and only if the $\theta$ at which the $i$-th coordinate vanishes is an end point of $J$, each end point of $J$ belongs to exactly one $i$, and $J$ is not a single point. At a lower end point $D_i>0$, at an upper end point $D_i<0$. If all $D_i>0$, then $J$ has a lower end point only; if all $D_i<0$, an upper end point only. Otherwise $J$ is empty or has one end point of each kind.
\end{proof}

\begin{lemma}\label{lem:hole}
Let $v$ be a vertex of $P$ and $g$ a set of $j\le2$ other vertices, not necessarily a face of $P$. For $T\in N_v$ with $g\subset T$ let $c(T,g)=1$ if all $5-j$ walls $z$ with $g\subset z\subset T$ are positive for $T$, $c(T,g)=-1$ if all of them are negative, and $c(T,g)=0$ otherwise. Then
\[\sum_{T\in N_v,\ T\supset g}c(T,g)=\begin{cases}w_{v\cup g}&\text{if $v\cup g$ is a face of $P$,}\\0&\text{otherwise.}\end{cases}\]
\end{lemma}
\begin{proof}
Work in the quotient of $\R^5$ by the span of $C_v$ and the vectors of $g$. It has dimension $4-j$. Let $u$ lie in no hyperplane spanned by four of the vectors $C_y$, and let $\bar u$ be its image. For all pairs $(T,z)$ with $g\subset z\subset T\in N_v$ add the sign of $z$ for $T$ if $\bar u$ lies in the cone of the images of the $4-j$ vectors of $z\setminus g$, and $0$ otherwise. The two terms of an inner wall cancel. The border walls give the sum of $s_t$ over the facets $t\supseteq v\cup g$ of $P$ for which the coordinates of $u$ outside $v\cup g$ are positive. This is $w_{v\cup g}$ if $v\cup g$ is a face, and $0$ if it is not.

Now fix $T$. Let $x_0,\dots,x_\ell$, $\ell=4-j$, be the images of the vectors of the vertices of $T\setminus g$, ordered so that $T=(g,x_0,\dots,x_\ell)$ up to orientation. The wall opposite $x_i$ gets from $T$ the orientation $(-1)^{j+i}(g,x_0,\dots,\widehat{x_i},\dots,x_\ell)$, up to a sign that depends only on $T$. So there is $\sigma=\pm1$, depending only on $T$ and $g$, such that the sign of this wall is $\sigma\,\sgn D_i$ for all $i$, with $D_i$ as in Lemma~\ref{lem:pencil}. By that lemma the contribution of $T$ is $\sigma$ if all $D_i>0$, $-\sigma$ if all $D_i<0$, and $0$ otherwise. If all walls are positive, then $\sgn D_i=\sigma$ for all $i$, and the contribution is $\sigma\cdot\sigma=1$. If all are negative, it is $-1$. So it is $c(T,g)$.
\end{proof}

For $T\in N_v$ let $a(T)\in\{0,\dots,5\}$ be the number of walls of $T$ that are positive for $T$. The set $g=\{y\}$ lies in all walls of $T$ except the one opposite to $y$, and $g=\{y,y'\}$ in the three walls opposite to the other three vertices. So $\sum_gc(T,g)$, over the subsets $g\subset T$ with $j$ elements, depends only on $a(T)$:
\begin{equation}\label{eq:tab}
\begin{array}{c|rrrrrr}
a(T)&5&4&3&2&1&0\\\hline
j=0&1&0&0&0&0&-1\\
j=1&5&1&0&0&-1&-5\\
j=2&10&4&1&-1&-4&-10
\end{array}
\end{equation}
For example, if $a(T)=3$ and the negative walls are opposite to $y$ and $y'$, then for $j=2$ only $g=\{y,y'\}$ has $c(T,g)\ne0$, and there it is $1$.

Let $n_a$ be the number of pairs $(v,T)$, $T\in N_v$, with $a(T)=a$. We sum Lemma~\ref{lem:hole} over all $v$ and all $g$ with $j$ elements. An edge $v\cup g$ of $P$ is counted twice, a triangle three times. By \eqref{eq:tab} and \eqref{eq:s4}--\eqref{eq:s2},
\begin{align*}
n_5-n_0&=5d+x,\\
5(n_5-n_0)+(n_4-n_1)&=2\bigl(9d+3x+\tfrac{p-q}2\bigr),\\
10(n_5-n_0)+4(n_4-n_1)+(n_3-n_2)&=3\bigl(6d+2x+2(p-q)\bigr).
\end{align*}
So $n_4-n_1=-7d+x+(p-q)$ and $n_3-n_2=-4d-8x+2(p-q)$. Let $H=\sum_v|N_v|=\sum_an_a$. Then
\begin{equation}\label{eq:H}
8d-8x+(p-q)=(n_5-n_0)-(n_4-n_1)+(n_3-n_2)\le H .
\end{equation}

\subsection{The size of the holes}
Let $v$ lie on $m_v$ edges and in $f_v$ facets of $P$, and let $i_v$ be the number of the edges of $Q_v$ that are not edges of $P$. Then $Q_v$ has $V-1$ vertices and $E-m_v+i_v$ edges, so by \eqref{eq:f5} it has $2(E-m_v+i_v)-6(V-1)+12=f-2m_v+2i_v+6$ facets. Exactly $f-f_v$ of them are facets of $P$. So $|N_v|=f_v-2m_v+2i_v+6$. With $\sum_vf_v=5f$, $\sum_vm_v=2E$ and $I=\sum_vi_v$,
\begin{equation}\label{eq:Hcount}
H=5f-4E+2I+6V .
\end{equation}

\begin{lemma}\label{lem:missing}
$I\le5\bar E$.
\end{lemma}
\begin{proof}
Let $a,b$ be two vertices of $P$ that are not joined by an edge. We show that $ab$ is an edge of $Q_v$ for at most five $v$. Project $\R^5$ along the line $ab$ to $\R^4$, and let $o$ be the common image of $a$ and $b$. For a set $X$ of other vertices, $ab$ is an edge of $\conv(X\cup\{a,b\})$ if and only if $o$ is not in the convex hull of the image of $X$: if $o$ is not in it, a hyperplane of $\R^4$ through $o$ that misses this hull gives a supporting hyperplane that contains only $a$ and $b$; if $o$ is in it, every supporting hyperplane through $a$ and $b$ contains a further point of $X$. As $ab$ is not an edge of $P$, the point $o$ lies in the convex hull of the images of all other vertices. By Carath\'eodory's theorem it lies in the convex hull of the images of at most five of them. If $v$ is not one of these five, $ab$ is not an edge of $Q_v$.
\end{proof}

\subsection{End of the proof}
We add \eqref{eq:H} and four times \eqref{eq:W}, and use $11p+9q\le11f$ and then \eqref{eq:f5} and \eqref{eq:Hcount}:
\begin{align*}
32d&\le H-(p-q)+12p+8q-2G=H+11p+9q-2G\le H+11f-2G\\
&=16f-4E+2I+6V-2(2f+2V-4)=12f-4E+2I+2V+8\\
&=20E+2I-70V+152\ \le\ 20E+10\bar E-70V+152 .
\end{align*}
Since $E=\binom V2-\bar E$, the last expression is $10V(V-1)-10\bar E-70V+152$. Dividing by $2$ gives $16d\le5V^2-40V+76-5\bar E$, which is \eqref{eq:B}.

If $n=5$, then $N\ge6$, $P$ has $V\le N$ vertices, and $5V^2-40V+76$ increases with $V\ge4$; so (B1) gives $16|\deg F|\le5N^2-40N+76$. For $k=5$ use $\D(n,5)=\D(5,n)$. This proves Theorem~\ref{thm:B}.\qed

\begin{remark}[exact form]\label{rem:exact}
Put $\Omega=\sum_\tau(p_\tau-1-2w_\tau)$, the sum over all triangles; it is $\ge0$ by Lemma~\ref{lem:wind}. If one keeps all terms, the proof gives, for $V\ge7$, in general position and for either sign of $d$,
\begin{equation}\label{eq:exact}
32d=20E+2I-70V+152-2q-2(n_0+n_2+n_4)-2\Omega .
\end{equation}
Indeed $H$ exceeds the middle of \eqref{eq:H} by $2(n_0+n_2+n_4)$, and \eqref{eq:W} becomes an equation if $\frac12\Omega$ is subtracted on the right. So a sequence of vertex maps whose degrees come near $\frac5{16}V^2$ would need almost all pairs of vertices joined by edges, few negative facets, few elements of the holes with an even number of positive walls, and $2w_\tau=p_\tau-1$ for most triangles. We do not know whether this is possible.
\end{remark}

\begin{remark}
Convexity is used twice: the hole at $v$ is closed without new vertices by facets of a polytope, and Lemma~\ref{lem:missing} uses the position of the vertices in space. We do not claim \eqref{eq:B} for other triangulated $4$-spheres. For them Theorem~\ref{thm:A} gives $|d|<\frac13f$.
\end{remark}

\section{Proof of Theorem~\ref{thm:C}}\label{sec:C}
We prove more.

\begin{theorem}\label{thm:family}
Let $m\ge5$ be odd and $0\le s\le m$. There are a simplicial $5$-polytope with $V=m+3s+2$ vertices and a vertex map on its boundary of degree
\begin{equation}\label{eq:family}
d=\frac{(m-1)(m-3)}8+s(m-3)+s(s-1).
\end{equation}
\end{theorem}

For $m=4s+1$, $s\ge1$, this is $V=7s+3$ and $d=s(2s-1)+s(4s-2)+s(s-1)=7s^2-4s$, which is Theorem~\ref{thm:C}. For $V\to\infty$ the constant $\frac17$ is the best that the family gives: with $m=\alpha V$, $s=\beta V$, $\alpha+3\beta=1$ the leading term $\frac{\alpha^2}8+\alpha\beta+\beta^2$ is largest for $\alpha=\frac47$, $\beta=\frac17$.

\subsection{The construction}
Let
\[\ga(y)=(\cos y,\ \sin y,\ \cos3y,\ \sin3y).\]
Then $\ga(y+\pi)=-\ga(y)$, and
\begin{equation}\label{eq:det}
\det\bigl(\ga(z_1),\ga(z_2),\ga(z_3),\ga(z_4)\bigr)=16\prod_{1\le a<b\le4}\sin(z_b-z_a).
\end{equation}
To see \eqref{eq:det}, pass to the rows $e^{-3iz},e^{-iz},e^{iz},e^{3iz}$. This multiplies the determinant by a constant and leads to $e^{-3i(z_1+\dots+z_4)}$ times the Vandermonde determinant of the numbers $e^{2iz_a}$, and $e^{2iz_b}-e^{2iz_a}=2i\,e^{i(z_a+z_b)}\sin(z_b-z_a)$. The constant is found by collecting factors: $(\frac i2)^2(2i)^6=16$. We need only that it is positive.

For whole numbers $i$ let $y_i=\pi i+\frac{\pi i}m$. As $m$ is odd, $y_{i+m}-y_i=(m+1)\pi$ is a multiple of $2\pi$, so $\ga(y_i)$ depends only on $i$ mod $m$. Choose $s$ of the $m$ residues; we call them \emph{doubled}. Go through $i=0,1,\dots,m-1$ and take one vertex $i$ with the vector $\ga(y_i)$ if $i$ is not doubled, and two consecutive vertices $i',i''$ with the vectors $\ga(y_i)$ and $\ga(y_i+\eps)$ if $i$ is doubled, where $\eps>0$ is very small. This gives a cycle of $L=m+s$ vertices. We call the $s$ edges $i'i''$ of the cycle \emph{short} and the other $m$ edges \emph{long}.

Let $K_1$ be the boundary of the cyclic polytope $C(L,4)$ with its vertices in this cyclic order. By Gale's condition its facets are the unions of two disjoint edges of the cycle. The orderings $(j,j+1,k,k+1)$ of the facets, with the two edges run through in the direction of the cycle, are well defined up to an even permutation, and they form a coherent orientation: in the order $1<\dots<L$ along the moment curve the sorted facets $(j,j+1,k,k+1)$ and $(1,k,k+1,L)$ have opposite signs, and $(L,1,k,k+1)$ is an odd permutation of the latter.

Let $K_0$ be the join of $K_1$ with two further points $a$ and $b$. It is the boundary complex of the convex hull of $C(L,4)\subset\R^4\subset\R^5$ and a segment $ab$ that crosses $\R^4$ in an interior point of $C(L,4)$. If $t$ is an oriented facet of $K_1$, then $(t,a)$ and $-(t,b)$ are coherent orientations. We embed $\R^4$ in $\R^5$ as the first four coordinates and put $C_a=e_5$, $C_b=-e_5$. Then the facets $t\cup\{a\}$ and $t\cup\{b\}$ both have the sign of $t$.

Finally we subdivide. For $h=a$ and $h=b$ and for every doubled $i$, one after the other, take the triangle $\tau=\{i',i'',h\}$ and add a new vertex $w$ just outside the polytope near an interior point of $\tau$, beyond exactly those facets that contain $\tau$. (Move an interior point of $\tau$ a little, away from an interior point of the polytope.) The convex hull is again a simplicial polytope, and its boundary complex is the stellar subdivision: every facet $\tau\cup\{y,y'\}$ is replaced by the three facets in which one vertex of $\tau$ is replaced by $w$. We put
\[C_w=-(C_{i'}+C_{i''}+C_h).\]
The triangles $\{i',i'',h\}$ are different, and a subdivision removes only faces that contain the subdivided triangle; so each of them is still a face when its turn comes. At the end there are $V=L+2+2s=m+3s+2$ vertices.

\subsection{Step 1: the degree on $K_0$ is $\frac{(m-1)(m-3)}8$}\label{ssec:step1}
This is the family of \cite[Theorem~5.2]{bear1}; we include the proof.

Let first $s=0$. For a facet $(j,j+1,k,k+1)$ of $K_1$ choose whole numbers with $j+1<k$ and $k+1<j+m$. By \eqref{eq:det} its sign is the sign of the product of the six sines of $y_{j+1}-y_j$, $y_{k+1}-y_k$ and the four differences between an end of the second and an end of the first edge. The first two are $\pi+\frac\pi m$, with negative sine. A difference $y_k-y_j=(k-j)(\pi+\frac\pi m)$ with $0<k-j<m$ has a sine of sign $(-1)^{k-j}$. The four mixed signs are $(-1)^{k-j},(-1)^{k-j-1},(-1)^{k-j+1},(-1)^{k-j}$, with product $+1$. So all facets are positive, and the degree is the number of facets whose cone contains a given generic $u$.

Take $u=\ga(t)$ with $0<t<\frac\pi m$, and let $e_j$ be the sign of $\sin(t-y_j)$. Then $e_0=+1$ and $e_j=(-1)^{j+1}$ for $1\le j\le m-1$, so in cyclic order the signs are $+,+,-,+,-,\dots,+,-$. By Cramer's rule and \eqref{eq:det} the coordinates of $u$ at the vertices of $(j,j+1,k,k+1)$ have the signs
\[-e_{j+1}e_ke_{k+1},\qquad e_je_ke_{k+1},\qquad -e_je_{j+1}e_{k+1},\qquad e_je_{j+1}e_k .\]
For example, in the first one $\sin(y_l-t)$ replaces $\sin(y_l-y_j)$ for $l=j+1,k,k+1$; this gives the sign $-e_{j+1}e_ke_{k+1}$, and the product of the signs of $\sin(y_{j+1}-y_j)$, $\sin(y_k-y_j)$, $\sin(y_{k+1}-y_j)$ is $(-1)(-1)^{k-j}(-1)^{k-j+1}=+1$. The others are similar. All four are positive if and only if $(e_j,e_{j+1})=(e_k,e_{k+1})=(-1,+1)$. There are $\frac{m-1}2$ edges of the cycle with these signs, no two of them with a common vertex. So the degree is $\binom{(m-1)/2}2=\frac{(m-1)(m-3)}8$.

Let now $s>0$, and fix a generic $u\in\R^4$, in no span of three of the vectors $\ga(y_i)$. Consider a facet that contains both $i'$ and $i''$ for some doubled $i$. As $\eps\to0$ its four vectors converge to vectors that belong to at most three different $\ga(y_l)$, and these are linearly independent. If $u$ were in the cone of the facet for arbitrarily small $\eps$, the coefficients would stay bounded, and in the limit $u$ would lie in the cone of at most three vectors. So for small $\eps$ the cone does not contain $u$. The other facets are the unions of two long edges that do not contain both vertices of a doubled residue. They correspond one to one, with orientation, to the facets for $s=0$, and their vectors converge to those of the case $s=0$. So the degree is the same for small $\eps$. All facet determinants are nonzero for small $\eps$ by \eqref{eq:det}.

For $u\in\R^5$ with a positive last coordinate, $u$ lies in the cone of $t\cup\{a\}$ if and only if its image in $\R^4$ lies in the cone of $t$, and it lies in no cone of a facet $t\cup\{b\}$. So the degree on $K_0$ is that on $K_1$.

\subsection{Step 2: a subdivision changes the degree by $-w_\tau$}\label{ssec:step2}
Let $\tau=\{x_1,x_2,x_3\}$ be the triangle to be subdivided, in the complex as it is before this subdivision, and let $t=\tau\cup\{y,y'\}$ be a facet. Take $u$ generic for the complexes before and after the subdivision, and write $u=\sum_i\alpha_iC_{x_i}+\beta C_y+\beta'C_{y'}$. In the facet in which $x_i$ is replaced by $w$, the vector $u$ has the coordinates $-\alpha_i$ at $w$, $\alpha_j-\alpha_i$ at the two other $x_j$, and $\beta,\beta'$. The sign of this facet is $-s_t$. As $\alpha_j-\alpha_i\ne0$ for $j\ne i$, exactly one $\alpha_i$ is the smallest. So if $\beta,\beta'>0$, the three new facets together contribute $-s_t$ to the degree if $\min_i\alpha_i<0$ and $0$ if $\min_i\alpha_i>0$, while $t$ contributed $0$ or $s_t$, respectively. In both cases the difference is $-s_t$. If $\beta$ or $\beta'$ is negative, nothing changes. The sum over all $t\supset\tau$ is $-W_\tau(u)=-w_\tau$.

In particular all new facet determinants are nonzero.

\subsection{Step 3: the winding numbers}\label{ssec:step3}
We show: \emph{if $\tau=\{i',i'',h\}$ and exactly $\nu$ triangles with the same $h$ have been subdivided before, then}
\[-w_\tau=\frac{m-3}2+\nu .\]

\emph{Before any subdivision.} The link of $\tau$ in $K_0$ is the link of the edge $i'i''$ in $K_1$. It is the cycle of the other $L-2$ vertices in their cyclic order; the edge from the vertex before $i'$ to the vertex after $i''$ comes from the facet that is the union of the two long edges at $i'$ and $i''$. We call it the \emph{closing edge}. The orientation of $K_1$ orients the link in the direction of the cycle; for the closing edge $(g,g')$ note that $(i',i'',g,g')$ is an even permutation of $(g,i',i'',g')$.

The map $R_\varphi$ of $\R^4$ that rotates the first two coordinates by $\varphi$ and the last two by $3\varphi$ sends $\ga(y)$ to $\ga(y+\varphi)$. So we may assume $y_i=0$. As $\eps\to0$, the plane spanned by $\ga(0)$ and $\ga(\eps)$ tends to the span of $\ga(0)=(1,0,1,0)$ and $\ga'(0)=(0,1,0,3)$. This is the kernel of the linear map $\Lambda(z)=(z_1-z_3,\ 3z_2-z_4)$, and
\[\Lambda(\ga(t))=(\cos t-\cos3t,\ 3\sin t-\sin3t)=4\sin^2t\,(\cos t,\ \sin t).\]
So in the limit the vertex with the vector $\ga(t)$ has the direction $t$ in the quotient plane. No $y_l$ with $l\not\equiv i$ is a multiple of $\pi$, so for small $\eps$ the directions differ from these by $O(\eps)$. By \eqref{eq:det} the sign of the facet $(i',i'',g,g')$, where $g,g'$ have the vectors $\ga(t),\ga(t')$, is the sign of $\sin\eps\,\sin t\,\sin(t-\eps)\,\sin t'\,\sin(t'-\eps)\,\sin(t'-t)$, hence that of $\sin(t'-t)$. So with the usual orientation of the plane the signs of the facets are the signs of the turns from $g$ to $g'$, and $2\pi w_\tau$ is the sum of these turns, each taken in $(-\pi,\pi)$.

The $m-2$ long edges of the link that are different from the closing edge have $t'-t=\pi+\frac\pi m+O(\eps)$, so each turns by $-(\pi-\frac\pi m)+O(\eps)$. The short edges turn by $O(\eps)$. The closing edge leads from the residue $i-1$ to $i+1$, that is from the direction $-\pi-\frac\pi m$ to $\pi+\frac\pi m$, up to $O(\eps)$, and turns by $\frac{2\pi}m+O(\eps)$. The sum is a multiple of $2\pi$, so it is
\[-(m-2)\Bigl(\pi-\frac\pi m\Bigr)+\frac{2\pi}m=-(m-3)\pi ,\]
and $w_\tau=-\frac{m-3}2$.

\emph{After earlier subdivisions.} A subdivision of $\{j',j'',h'\}$ with $h'\ne h$ changes only facets that contain $h'$, and no facet contains both $a$ and $b$. So it does not change the link of $\tau$. A subdivision of $\{j',j'',h\}$, $j\ne i$, replaces in the link of $\tau$ the short edge $j'j''$ by the path $j',w,j''$. Let $\theta'$ and $\theta''$ be the directions of $j'$ and $j''$. The sine of $\theta''-\theta'$ is positive, because the facet $(i',i'',j',j'')$ has by \eqref{eq:det} the sign of $\sin^2\eps\,\sin(t)\sin(t+\eps)\sin(t-\eps)\sin(t)>0$, where $t$ and $t+\eps$ are the parameters of $j'$ and $j''$. So $\theta''=\theta'+\delta$ with a small $\delta>0$. In the quotient, $C_h$ becomes $0$, and $C_w$ becomes minus the sum of the images of $C_{j'}$ and $C_{j''}$. So the direction of $w$ is $\theta'+\pi+\delta'$ with $0<\delta'<\delta$. The turn from $j'$ to $w$ is $-\pi+\delta'$, and the turn from $w$ to $j''$ is $-\pi+\delta-\delta'$. Their sum is $\delta-2\pi$ instead of $\delta$. So every earlier subdivision with the same $h$ lowers $w_\tau$ by $1$.

For $h=b$ the signs of the facets $t\cup\{b\}$ are the signs of the facets $t\cup\{a\}$, and the quotient plane is the same. So the result is the same.

\subsection{Step 4: the sum}
By Steps 1 to 3 the degree at the end is
\[\frac{(m-1)(m-3)}8+2\sum_{\nu=0}^{s-1}\Bigl(\frac{m-3}2+\nu\Bigr)=\frac{(m-1)(m-3)}8+s(m-3)+s(s-1).\]
This proves Theorem~\ref{thm:family} and Theorem~\ref{thm:C}. To get a fewnomial map with this degree, move the vertices and the vectors slightly, so that all maximal minors are nonzero; this changes neither the boundary complex nor the degree. Then use (B1).\qed

\section{Proof of Proposition~\ref{prop:D}}\label{sec:D}
Let the vertices $1,\dots,V$ of $C(V,n)$ lie on the moment curve $(t,t^2,\dots,t^n)$ at $t_1<\dots<t_V$, and put
\[C_i=(-1)^i(1,t_i,\dots,t_i^{n-1}).\]
By Gale's evenness condition the facets are as follows, where a \emph{pair} is a set $\{i,i+1\}$.
\begin{itemize}[leftmargin=2em]
\item $n=2r$: (I) $r$ disjoint pairs; (II) $\{1,V\}$ and $r-1$ disjoint pairs in between.
\item $n=2r+1$: (I) $\{1\}$ and $r$ disjoint pairs; (II) $r$ disjoint pairs and $\{V\}$.
\end{itemize}
Write each facet in increasing order. By the Vandermonde determinant of the points $(1,t,\dots,t^n)$ its orientation is, up to a common factor, $(-1)^{\#\{i\in t:\,i>x\}}$ for any vertex $x$ outside the facet $t$. This is $+1$ for the facets (I) and $-1$ for the facets (II). The determinant of the vectors $C_i$ has the sign $(-1)^{\sum i}$. A pair has an odd sum. So for $n=2r$ the sign is $(-1)^r$ for (I) and $(-1)^{1+V+r-1}=(-1)^{r-1}$ for (II), since $V$ is odd. For $n=2r+1$ it is $(-1)^{1+r}$ for (I) and $(-1)^{r+V}=(-1)^r$ for (II), since $V$ is even. Together with the orientation all facets have the same sign $s_t$. So $|d|$ is the number of facets whose cone contains a given generic vector.

Take $u=(1,\theta,\dots,\theta^{n-1})$ with $\theta>t_V$. By Cramer's rule and the Vandermonde determinant the coordinate of $u$ at the vertex $i$ in place $\ell$ of a facet has the sign $(-1)^{i+n-\ell}$. So the cone of a facet contains $u$ if and only if $i\equiv n-\ell\pmod2$ for the vertex $i$ in place $\ell$, for $\ell=1,\dots,n$.

Let $n=2r$. In (II) the vertex $V$ is in place $n$ and is odd, so (II) does not occur. In (I) every pair $\{i,i+1\}$ occupies places $\ell,\ell+1$ with $\ell$ odd. So the condition is that $i$ is odd for each of the $r$ pairs. The possible pairs are those with $i=1,3,\dots,V-2$. There are $\frac{V-1}2$ of them, they are pairwise disjoint, and any $r$ of them give a facet.

Let $n=2r+1$. In (I) the vertex $1$ is in place $1$, and $1\not\equiv n-1$, so (I) does not occur. In (II) the vertex $V$ in place $n$ satisfies the condition, and the pairs occupy places $\ell,\ell+1$ with $\ell$ odd, so $i$ must be even. The possible pairs in front of $V$ are those with $i=2,4,\dots,V-2$. There are $\frac{V-2}2$ of them, they are pairwise disjoint, and any $r$ of them together with $V$ give a facet.\qed

\medskip
For $n=4$ this is the degree of the maps in \cite[Theorem~5.2]{bear1}. The systems with $\binom{N-1}n$ positive solutions that Bihan constructed recently \cite[Theorem~1.2 and Section~5.4]{bihan2026positive} have exponents and coefficients of the same kind: up to alternating signs of the columns of $C$, both matrices have only positive maximal minors. The degree of a vertex map depends only on the signs of these minors. So for $N\not\equiv n\pmod2$ the number in Proposition~\ref{prop:D}, with $V=N$, is also the absolute value of the degree of his systems.

\section{Few monomials}\label{sec:small}

For $N=n+1$ the Newton polytope is a simplex, and the largest value of $|\deg F|$ is $1$ (Lemma~\ref{lem:pencil}). Together with (B3), the formula for $n=3$, and the values $\max\D(4,4)=6$ and $\max\D(4,5)=8$, whose upper bounds rest on a complete computation \cite[Theorem~7.1]{bear1}, this gives the largest value for all $n\ge1$ and $k\ge0$ with $N\le10$. The first open cases have $N=11$ monomials: $n=k=5$, and $\{n,k\}=\{4,6\}$.

For $n=5$ Table~\ref{tab:small} compares lower and upper bounds.

\begin{table}[ht]\centering\small\setlength{\tabcolsep}{4.6pt}
\begin{tabular}{lrrrrrrrrrrrrr}\toprule
$N$ & 6&7&8&9&10&11&12&13&14&15&16&17&18\\\midrule
exact value or example & \textbf1&\textbf1&\textbf3&\textbf4&\textbf8&10&14&16&19&22&26&28&29\\
from Section~\ref{sec:C} or~\ref{sec:D} & 1&1&3&3&6&6&10&10&15&15&21&21&28\\\midrule
Theorem~\ref{thm:B} & 1&2&4&7&11&15&19&25&31&37&44&52&61\\
(B2) & --&1&3&6&17&27&35&44&54&65&77&90&104\\\bottomrule
\end{tabular}
\caption{Five variables. Bold: exact maxima, from (B3) and \cite{bear1}; the value for $N=10$ is computer-assisted. For $N\ge11$ the first line gives the degrees of the computed examples of Appendix~\ref{app:examples}; the largest value may be larger. The bounds are rounded down; for (B2) at $N=7$ the bound is $|\deg F|\le1$ of \cite[Theorem~2]{bihan2026descartes}.}\label{tab:small}
\end{table}

The entries with $N\ge11$ in the first line were found by a random search that moves the vertices of the polytope and the vectors. They were then rounded to integers, and convexity, the facets and the degree were recomputed in integer arithmetic. So they are proved lower bounds. The searches were short, and larger degrees may well exist.

In particular
\[10\le\max\D(5,5)\le15 .\]

\section{A difference between four and five dimensions}\label{sec:diff}

For $n=4$ the limit points of $\max\D(4,N-5)/N^2$ lie between $\frac18$ and $\frac16$. By \repo{n4-one-sixth-all-shapes} (Theorems 9 to 11 there) it would be $\frac18$ if the following held: every set of triangles of a simplicial $4$-polytope with $V$ vertices, no two of them with a common edge, has only $o(V^2)$ elements. We do not know whether this is true. The same statement for $5$-polytopes is false:

\begin{proposition}\label{prop:triangles}
For every $\nu\ge2$ there is a simplicial $5$-polytope with $V=4\nu-1$ vertices and $\nu^2>V^2/16$ triangular faces no two of which have a common edge.
\end{proposition}
\begin{proof}
Consider the following $4\nu-1$ vectors in $\R^6$, with whole numbers $x,y,z$:
\begin{align*}
a_x&=(x^2,-2x,0,1,0,0),&&0\le x<\nu,\\
b_y&=(y^2,0,-2y,0,1,0),&&0\le y<\nu,\\
c_z&=(z^2,2z,2z,1,1,2),&&-2(\nu-1)\le z\le0 .
\end{align*}
The linear form $\phi_{ij}$ with the coefficients $(1,i,j,i^2,j^2,ij)$ has the values $\phi_{ij}(a_x)=(x-i)^2$, $\phi_{ij}(b_y)=(y-j)^2$ and $\phi_{ij}(c_z)=(z+i+j)^2$. For $0\le i,j<\nu$ it is therefore nonnegative on all these vectors, and it vanishes exactly at $a_i$, $b_j$ and $c_{-i-j}$. These three vectors are linearly independent, as their last three coordinates show.

The sum $\Phi$ of the $\phi_{ij}$ with $0\le i,j<\nu$ is positive on all $4\nu-1$ vectors, since $\nu\ge2$. The vectors span $\R^6$, because $a_0$, $b_0$, $c_0$, $a_1$, $b_1$, $c_{-1}$ are linearly independent. So the hyperplane $\Phi=1$ cuts the cone that they span in a $5$-polytope $P_0$. Each of the vectors is on the zero set of some $\phi_{ij}$; so it spans an extreme ray and gives a vertex of $P_0$, and for each pair $(i,j)$ the vertices of $a_i,b_j,c_{-i-j}$ form a triangular face of $P_0$. Any two of the numbers $i$, $j$, $i+j$ determine the third. So any two of these $\nu^2$ triangles have at most one common vertex.

Now move the vertices of $P_0$ slightly into general position. The polytope becomes simplicial, all points stay vertices, and the $\nu^2$ triangles stay faces, because for each of them there is a hyperplane that contains its three vertices and has all other vertices strictly on one side. Finally $16\nu^2>(4\nu-1)^2$.
\end{proof}

So a proof of the constant $\frac18$ for $n=4$ along that way has to use something that is special to four dimensions.

\section{What is open}\label{sec:open}

\begin{question}
For which $n\ge6$ is $\kappa_n$ best possible as the factor of $M(n,N)$ for $N\to\infty$? It is best possible for $n=3$ \cite{bear1}. It is not for $n=4$, by \repo{n4-one-sixth-all-shapes}, and not for $n=5$, by Theorem~\ref{thm:B}. Can the count on the hole at a vertex be carried out for $n\ge6$, and does it improve $\kappa_n$ there?
\end{question}

For large $n$ the gap is wide: Proposition~\ref{prop:D} gives only the factor $2^{-r}$ of $M(n,N)$ for even $n$ and $2^{-r-1}$ for odd $n$.

\begin{question}
What is the constant for $n=5$, that is, $\lim\max\D(5,N-6)/N^2$, if the limit exists? By Corollary~\ref{cor:five} the limit points lie between $\frac17$ and $\frac5{16}$. We have no reason to believe that one of the two bounds is the true value.
\end{question}

\begin{question}
Is there a family for $n=5$ with a constant above $\frac17$? Table~\ref{tab:small} contains examples with $11\le N\le18$ whose degree is larger than the values of Sections~\ref{sec:C} and~\ref{sec:D}. This says nothing about large $N$.
\end{question}

\begin{question}
What is the largest degree of a vertex map on the cyclic polytope $C(V,5)$? Proposition~\ref{prop:D} gives $\frac{(V-2)(V-4)}8$ for even $V$. Is the constant $\frac18$, as it is for $C(V,4)$ \cite{bear2}? The proof in \cite{bear2} bounds the linking number of a polygon with its antipode. For $C(V,5)$ we know no bound better than Theorem~\ref{thm:B}.
\end{question}

\begin{question}
What is $\max\D(5,5)$? It lies between $10$ and $15$.
\end{question}

\begin{question}
What is the constant for $n=4$, that is, $\lim\max\D(4,N-5)/N^2$, if the limit exists? The limit points lie between $\frac18$ and $\frac16$. Theorem~\ref{thm:C} gives no information about it: the construction uses the two additional vertices $a$ and $b$, and we know no analogue for $n=4$ with a constant above $\frac18$.
\end{question}

\appendix
\section{How the results were checked}\label{app:checks}

All readers and all programs mentioned here are AI agents (Claude, by Anthropic) and programs written by them. ``Reader'' never means a human. The readers had contexts of their own, but they were started and briefed by the AI sessions that worked on the project, so they are not independent in the usual sense. \textbf{No human has read the proofs.} Tests are evidence for correct bookkeeping, not a proof.

\begin{enumerate}[leftmargin=2em]
\item \emph{Before this paper.} Two readers, called B470 and B471 in \repo{all-dimensions}, derived Theorems~\ref{thm:A}, \ref{thm:B}, \ref{thm:C} and Proposition~\ref{prop:triangles} again from an earlier text, each with programs of its own, and found no error; B471 did not see the report of B470. Proposition~\ref{prop:D} and the strictness in Theorem~\ref{thm:A} were read by B471 only, and Remark~\ref{rem:exact} by B470 only. Their reports and programs are public there.
\item \emph{While this paper was written.} The AI session that wrote this text derived every step again and wrote new programs from the definitions in this paper, without using the earlier ones. All signs were computed in integer or rational arithmetic; for Theorem~\ref{thm:family} the vectors $\ga(y)$ were first rounded to twelve decimals. The results are in Table~\ref{tab:checks}. No test failed.
\item \emph{The finished text.} One further reader (an AI agent, Claude) read the complete text of this paper with its appendices, without the author's notes, programs and earlier reports. It derived all proofs again and wrote its own programs from the definitions given here: $76{,}732$ vertex maps for Theorem~\ref{thm:A} and its identities, $14{,}016$ maps for Theorem~\ref{thm:B} with every intermediate step ($7$ to $13$ vertices, up to $26$ pairs without an edge), $18$ pairs $(m,s)$ for Theorem~\ref{thm:family}, small cases of Propositions~\ref{prop:D} and~\ref{prop:triangles}, and all eight examples of Appendix~\ref{app:examples}. It compared the quotations from Bihan's two papers, from \cite{hattorimasuda}, \cite{ryabichev} and \cite{bgt} with the sources. It found no wrong statement and no gap in a proof, and it made $20$ smaller points, one of them that this paragraph was still missing. They led, among other things, to the references \cite{bihan2026positive}, \cite{panov} and \cite{am}, to the exact comparison of Theorems~\ref{thm:A} and~\ref{thm:B} for $n=5$, to the words ``for large $N$'' in the comparison with cyclic polytopes, and to a more precise choice of $u$ in the proof of Lemma~\ref{lem:hole} and in Section~\ref{ssec:step2}. These changes, and this paragraph, were made after that reading and were read again only by the session that wrote the paper.
\end{enumerate}

\begin{table}[ht]\centering\small
\begin{tabular}{>{\raggedright\arraybackslash}p{0.27\textwidth}>{\raggedright\arraybackslash}p{0.63\textwidth}}\toprule
statement & what was tested\\\midrule
Proposition~\ref{prop:HM}, Lemmas~\ref{lem:link}, \ref{lem:wind}, Theorem~\ref{thm:A} & all identities (independence of $u$, symmetry, \eqref{eq:hm} for every $i$), $G=\sum h_ig(i)$, the inequality of Lemma~\ref{lem:wind} at every face with $n-2$ vertices, and \eqref{eq:A} with strictness: about $101{,}000$ vertex maps for $n=3,\dots,8$, on triangulated spheres made by random bistellar flips (not only polytopes), $4$ to $16$ vertices; for $596$ of the maps the degree was first raised by a random climb\\\addlinespace
Theorem~\ref{thm:B} with every step of its proof & border and inner walls, their signs, Lemma~\ref{lem:hole} for every $v$ and $g$, \eqref{eq:s4}--\eqref{eq:W}, the values of $n_a-n_{5-a}$, \eqref{eq:Hcount}, Lemma~\ref{lem:missing}, \eqref{eq:exact}, \eqref{eq:B}: $1458$ vertex maps on $486$ convex $5$-polytopes with $7$ to $12$ vertices and up to $12$ pairs without an edge\\\addlinespace
Theorem~\ref{thm:family} & $21$ pairs $(m,s)$, up to $V=31$: convexity with rational coordinates, all facet signs, and the degree after every single subdivision\\\addlinespace
Proposition~\ref{prop:D} & $n=2,\dots,8$, up to $19$ vertices\\\addlinespace
Proposition~\ref{prop:triangles} & $\nu=2,\dots,12$, all conditions of the proof\\\addlinespace
Table~\ref{tab:small}, Appendix~\ref{app:examples} & all maximal minors, the facets, the degree by \eqref{eq:deg} and by Bihan's facet formula \cite[Theorem~A]{bihan2026sparse} for each example; the bounds in the lower lines\\\addlinespace
Formula \eqref{eq:det} & numerically at $1000$ random points\\
\bottomrule
\end{tabular}
\caption{Tests made for this paper.}\label{tab:checks}
\end{table}

\subsection*{What was not checked}
The results of \cite{bihan2026sparse,bihan2026descartes}, \cite{bear1}, \cite{bear2} and \cite{bearrepo} that are quoted here were not proved again. (Bihan's facet formula was used in the test of the example with $11$ monomials.) Nothing in this paper is formalised in Lean. For $n=4$, the bound of \repo{n4-one-sixth-all-shapes} is checked in Lean there.

\section{Literature}\label{app:lit}
The searches for this subject, in December 2026, covered arXiv, alphaXiv, OpenAlex (including the works that cite Bihan's two papers), Hexagon, Zenodo, zbMATH Open and the open web. \textbf{MathSciNet and Google Scholar were not searched}, and the literature on Todd genera in toric topology only briefly. Preprints of the last weeks may be missing. That we found no earlier source for a statement does not show that it is new.

A narrower problem has been studied more: simplicial maps of given degree from a triangulated sphere to the boundary of a simplex, where only $n+1$ image points are allowed; see Ryabichev \cite{ryabichev}, Basak, Gupta and Trivedi \cite{bgt}, Apolonskaya and Musin \cite{am}, and the papers cited there. Lee's paper \cite{lee} uses winding numbers for the face numbers of one polytope; we could not get it and know it only from its review.

\section{The examples of Table~\ref{tab:small}}\label{app:examples}
For each $N$ the first five rows are the coordinates of the vertices $a_1,\dots,a_N$ of a simplicial $5$-polytope, and the last five rows those of the vectors $C_1,\dots,C_N$, columnwise. All maximal minors of the matrix with columns $(1,a_i)$ and of the matrix $(C_i)$ are nonzero, so by (B1) these are also exponents and coefficients of fewnomial maps with this $|\deg F|$.

\medskip
\noindent\begin{minipage}{\linewidth}
$N=11$, $|d|=10$, 50 facets:
\begin{center}\scriptsize\setlength{\arraycolsep}{3.0pt}
$\begin{array}{rrrrrrrrrrr}
13&85&7&29&50&-26&17&21&3&18&31\\
37&22&43&24&38&38&6&-10&100&56&38\\
61&1&-7&5&-1&4&35&-10&33&14&11\\
-18&-45&2&-10&0&21&14&-81&-26&15&12\\
0&38&21&-10&8&11&19&-13&-29&9&44\\[2pt]\hline\rule{0pt}{8pt}{-6}&-4&36&-13&-53&-36&39&34&-8&84&-57\\
17&37&-18&58&-30&-2&-49&-11&-48&4&65\\
-32&-95&-20&53&-11&-59&40&-2&48&-38&59\\
64&5&96&72&3&-80&59&-100&-26&41&-20\\
-77&-31&-8&-3&-87&-15&49&13&78&-34&8
\end{array}$\end{center}
\end{minipage}
\medskip
\noindent\begin{minipage}{\linewidth}
$N=12$, $|d|=14$, 60 facets:
\begin{center}\scriptsize\setlength{\arraycolsep}{3.0pt}
$\begin{array}{rrrrrrrrrrrr}
1&42&-29&-76&19&-18&0&-23&8&7&56&13\\
31&24&-37&50&33&-44&-59&-14&-13&17&-7&19\\
27&3&-49&16&-59&3&49&-3&-48&33&12&16\\
-2&61&19&11&0&62&-14&-47&-42&-22&-8&-17\\
20&-24&72&-6&9&-42&4&-13&-63&2&31&9\\[2pt]\hline\rule{0pt}{8pt}{5}&2&-2&-3&2&-8&4&2&7&-6&-4&0\\
0&1&8&3&-9&-4&-8&-4&4&3&-1&4\\
8&-4&-2&-3&1&9&-8&2&5&1&-1&-4\\
-4&-7&5&2&6&2&5&-5&3&6&-4&7\\
6&-5&-7&8&1&-1&-1&-7&-1&-6&6&7
\end{array}$\end{center}
\end{minipage}
\medskip
\noindent\begin{minipage}{\linewidth}
$N=13$, $|d|=16$, 72 facets:
\begin{center}\scriptsize\setlength{\arraycolsep}{3.0pt}
$\begin{array}{rrrrrrrrrrrrr}
-3&-11&-12&8&-5&18&5&11&23&-17&-6&-21&12\\
2&8&-17&27&-7&-21&4&8&-3&-20&11&11&-3\\
6&15&11&3&13&0&-21&-18&9&-21&-16&8&11\\
-18&3&9&-19&3&-21&13&20&10&-7&-12&9&9\\
-34&1&1&6&4&7&-24&7&-2&4&18&2&10\\[2pt]\hline\rule{0pt}{8pt}{-7}&4&7&4&-3&-6&8&-7&-5&1&8&-4&8\\
-7&-4&4&3&-6&3&-8&-2&6&3&23&-2&-8\\
-6&-3&3&6&6&6&2&3&-4&-2&-25&8&-6\\
1&8&3&0&-1&2&-2&14&0&-8&4&-8&-4\\
-6&6&-4&-4&-5&8&9&-9&-5&-2&19&4&-5
\end{array}$\end{center}
\end{minipage}
\medskip
\noindent\begin{minipage}{\linewidth}
$N=14$, $|d|=19$, 86 facets:
\begin{center}\scriptsize\setlength{\arraycolsep}{3.0pt}
$\begin{array}{rrrrrrrrrrrrrr}
67&8&-77&61&120&44&-32&-210&-65&31&103&-33&39&-57\\
4&97&85&-158&49&-6&59&-110&-41&60&-155&-13&71&59\\
71&9&-121&-206&-75&35&77&36&10&17&140&-6&24&-12\\
-31&-16&127&17&31&-67&205&-5&-72&-69&87&-87&-54&-64\\
35&-14&-171&41&116&61&119&94&-63&-38&-135&-23&-22&0\\[2pt]\hline\rule{0pt}{8pt}{2}&5&4&2&-4&4&-2&3&-6&2&-2&4&-1&-8\\
4&-2&10&2&-4&5&-2&-7&1&-5&1&-2&5&-1\\
-2&1&-9&4&-7&7&6&-5&1&4&-2&-5&0&1\\
-3&-1&14&-7&-4&5&-7&7&-8&0&5&-3&-2&1\\
5&8&-9&4&-2&-2&-5&-8&-8&0&5&1&-2&4
\end{array}$\end{center}
\end{minipage}
\medskip
\noindent\begin{minipage}{\linewidth}
$N=15$, $|d|=22$, 110 facets:
\begin{center}\tiny\setlength{\arraycolsep}{2.2pt}
$\begin{array}{rrrrrrrrrrrrrrr}
75&-13&-55&-62&-131&-133&40&124&118&96&-15&50&-79&52&-68\\
-114&16&53&48&-59&-62&151&97&-32&55&-31&-111&115&-127&2\\
-8&-56&-108&-94&75&85&24&-49&-32&189&-108&64&94&-22&-55\\
34&1&-109&-116&-69&51&133&-6&15&-173&18&4&130&70&16\\
44&-282&-1&38&19&34&-21&58&52&2&59&-82&29&5&47\\[2pt]\hline\rule{0pt}{8pt}{4}&4&-6&14&-6&1&-6&2&-1&3&2&-2&-11&-1&-2\\
4&1&7&-3&2&8&7&2&-4&2&-5&-6&-18&3&-4\\
0&4&-1&5&1&7&2&-3&-1&-6&2&3&0&-7&-7\\
-9&-8&1&-1&-5&6&1&-7&-3&3&8&7&-2&2&-2\\
5&2&9&-7&-3&0&-8&6&-15&1&6&-2&12&-7&-6
\end{array}$\end{center}
\end{minipage}
\medskip
\noindent\begin{minipage}{\linewidth}
$N=16$, $|d|=26$, 134 facets:
\begin{center}\tiny\setlength{\arraycolsep}{2.2pt}
$\begin{array}{rrrrrrrrrrrrrrrr}
-1278&-652&0&1288&2593&2772&2249&685&-110&-3224&-2226&-1570&950&-876&446&-1047\\
1367&-919&-3116&-3886&-1059&2643&1862&1474&-469&294&-137&1451&-475&-46&482&533\\
-1004&-2722&-1338&977&2551&1984&-529&-2432&-734&2614&1889&908&539&92&-1980&-815\\
-881&-878&-39&-80&-203&68&673&1474&5218&687&-346&-797&-2103&262&-2669&-384\\
461&541&881&1089&1199&854&560&84&-1998&-129&180&432&-5843&818&246&624\\[2pt]\hline\rule{0pt}{8pt}{-6}&1&-1&5&-3&5&-3&3&-8&5&0&-2&-6&1&2&2\\
4&1&0&5&-3&2&-9&0&-3&-5&-2&-7&4&5&3&-5\\
4&2&5&0&5&1&-1&1&-8&6&-5&-4&2&-7&-7&0\\
5&1&2&2&0&4&1&-3&8&-5&3&-5&-5&-4&-2&4\\
0&16&-13&8&-3&1&7&-5&-1&1&-4&3&4&2&-6&2
\end{array}$\end{center}
\end{minipage}
\medskip
\noindent\begin{minipage}{\linewidth}
$N=17$, $|d|=28$, 140 facets:
\begin{center}\tiny\setlength{\arraycolsep}{1.7pt}
$\begin{array}{rrrrrrrrrrrrrrrrr}
1505&987&-1036&-2397&-2549&-1097&-1572&-416&-166&3680&1860&1861&-547&108&1012&837&-2071\\
-751&2544&3177&2422&-852&-3664&-2668&-531&282&177&513&-1232&110&1&-185&-189&844\\
1090&2507&163&-1915&-2019&-491&412&2721&1490&-3594&-1783&-41&458&-463&1983&564&-1082\\
980&943&675&790&763&526&-136&-1459&-5464&-1642&210&870&759&345&2304&723&-1187\\
486&705&908&844&708&516&643&674&-41&-321&122&337&-6458&773&93&630&-618\\[2pt]\hline\rule{0pt}{8pt}{-2}&1&1&10&-16&13&-4&0&1&2&7&-9&-6&-6&5&6&2\\
-2&-13&3&-7&9&-4&3&1&1&5&2&4&-1&-2&1&0&-5\\
4&-1&1&2&-2&4&1&-2&4&-3&4&-3&-3&-5&0&3&-7\\
-6&-15&-4&-7&-17&-3&4&-1&5&-2&11&8&-4&8&13&5&1\\
2&91&-33&27&-42&7&8&-9&2&1&-7&3&4&11&-20&6&0
\end{array}$\end{center}
\end{minipage}
\medskip
\noindent\begin{minipage}{\linewidth}
$N=18$, $|d|=29$, 192 facets:
\begin{center}\tiny\setlength{\arraycolsep}{1.7pt}
$\begin{array}{rrrrrrrrrrrrrrrrrr}
24&-27&-13&-28&50&-132&57&188&1&-5&18&133&43&-49&-1038&760&-351&369\\
193&51&-207&-113&152&582&610&338&-44&-582&-627&-477&-228&136&-12&40&86&101\\
-41&-288&-604&-681&-493&-31&295&494&527&338&173&159&130&140&89&-47&-59&-100\\
-475&-185&203&352&280&220&242&320&392&434&133&-254&-542&-685&16&-17&-239&-195\\
-392&-577&-297&77&570&425&204&-121&-356&-192&176&478&485&106&33&-11&-298&-310\\[2pt]\hline\rule{0pt}{8pt}{2}&25&-7&2&-5&1&1&1&-6&15&-6&8&-6&0&-8&0&-2&-4\\
11&0&-2&2&-2&-1&-2&5&-3&-6&-1&-4&5&-6&12&-7&-5&-1\\
-1&-7&1&1&-7&5&-7&3&-5&10&0&-6&7&-3&-3&7&2&-3\\
6&0&8&-5&6&-2&0&3&-7&22&-9&2&4&-5&-2&-2&1&-4\\
8&17&-2&-1&1&0&3&-5&7&-5&7&-4&7&-9&-9&6&-2&-9
\end{array}$\end{center}
\end{minipage}

\subsection*{Acknowledgement}
The results were found by AI agents (Claude, by Anthropic), which also wrote the programs and the text; the author directed the work. Every reading and check mentioned in this paper was made by AI agents (Appendix~\ref{app:checks}). The paper has not yet been checked by a human reader. The author thanks F.~Bihan for posing the question.

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}